\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\hypersetup{hidelinks,pdftitle={Projective-plane determinant bounds for sparse binary matrices},pdfauthor={John Tripodo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\tr}{\operatorname{tr}}
\title{Projective-plane determinant bounds\\for sparse binary matrices}
\author{John Tripodo\thanks{\copyright\ 2026 John Tripodo. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. ORCID: \href{https://orcid.org/0009-0006-9180-4953}{0009-0006-9180-4953}. Version 1.1; version 1.0 is dated 21 October 2026. The theorem and its proof are unchanged from version 1.0; see ``Changes from version 1.0'' at the end of Section~\ref{sec:scope}.}}
\date{1 December 2026}
\begin{document}
\maketitle

\begin{abstract}
How large can the determinant of an $n\times n$ matrix with entries in $\{0,1\}$ be if the matrix has at most
$rn$ ones, with no restriction on individual rows or columns? For an integer $r\ge 3$ put $v=r^2-r+1$ and
$D_r=r\,(r-1)^{(v-1)/2}$, the absolute determinant of the incidence matrix of a projective plane of order $r-1$
whenever such a plane exists. We prove that for every $3\le r\le 14$ the answer is at most $D_r^{\,n/v}$.
At positive order, direct sums of plane incidence matrices attain this bound exactly when such a plane exists
and $v$ divides $n$. More precisely, every $n\times n$ binary matrix
$A$ with $e$ ones satisfies
\[
|\det A|\le \exp\!\bigl(n\,\ell_r+\alpha_r\,(e-rn)\bigr),\qquad \ell_r=\tfrac1v\log D_r,
\]
with an explicit constant $\alpha_r>0$, and equality holds exactly for direct sums of incidence matrices of
projective planes of order $r-1$, up to row and column permutations. The case $r=3$,
$|\det A|\le 24^{n/7}$ for at most $3n$ ones, is the sparse determinant conjecture of Bruhn and Rautenbach,
recorded as Conjecture~1 by Araujo, Balogh and Wang. The proof combines a degree-normalised Gram matrix, a
quadratic majorant of the logarithm, a convex-tangent decomposition over the ones of the matrix, and cofactor
expansion along low-degree lines. The only computer-assisted step is a finite exact-integer certificate of an
explicit two-variable inequality for each $r$, which covers every unbounded degree tail rigorously. The
inequalities are also formalised in Lean~4.
\end{abstract}

\section{Introduction}

\paragraph{The problem.}
A \emph{binary matrix} is a square matrix with entries in $\{0,1\}$; its number of ones is denoted by $e$. We ask
for the largest $|\det A|$ among $n\times n$ binary matrices with $e\le rn$, where $r$ is a fixed integer. Only
the total number of ones is bounded: a single row or column may be completely full. This is weaker than fixing
every row sum, or bounding every row and column sum by $r$, and it is the setting of the conjecture below.

\paragraph{The extremal examples.}
A projective plane of order $t$ has $v=t^2+t+1$ points and $v$ lines; every line has $r=t+1$ points, every point
lies on $r$ lines, and two distinct lines meet in exactly one point. Its $v\times v$ incidence matrix $B$
therefore has $r$ ones in every row and column and satisfies $BB^{\top}=tI+J$, where $J$ is the all-ones matrix.
The eigenvalues of $tI+J$ are $t$ (with multiplicity $v-1$) and $t+v=r^2$, so
\[
|\det B|=\bigl(r^2\,t^{\,v-1}\bigr)^{1/2}=r\,t^{(v-1)/2}=D_r .
\]
For $r=3$ this is the Fano plane: $v=7$, and for instance the circulant matrix with first row $(1,1,0,1,0,0,0)$
has three ones per row and determinant $D_3=3\cdot 2^3=24$. A direct sum of $n/v$ such blocks is an
$n\times n$ binary matrix with exactly $rn$ ones and $|\det|=D_r^{\,n/v}$.

\paragraph{The result.}
We prove that for $3\le r\le 14$ the bound $D_r^{\,n/v}$ holds for every $n$. At positive order the bound is
attained precisely by these examples, up to row and column permutations. Thus attainment requires a plane of
order $r-1$ and divisibility of $n$ by $v$.
The statement we actually prove (Theorem~\ref{thm:main}) is stronger: it bounds $|\det A|$ for \emph{every}
number of ones $e$, by an expression that grows by the factor $e^{\alpha_r}$ for each additional one. This
\emph{all-count} form is not a luxury. The proof removes low-degree rows by cofactor expansion, and a cofactor
minor of a matrix with average degree at most $r$ can have average degree larger than $r$. An inequality that
only speaks about $e\le rn$ cannot be applied to such a minor; the all-count inequality can.

\paragraph{Earlier work.}
Ryser's bound for a fixed order and a fixed total number of ones has symmetric designs as its equality
matrices~\cite[Theorem~3]{Ry}; at the plane parameters $n=v$, $e=rn$ it gives the value $D_r$. The plane blocks
and their determinant rates are classical; see also Scheinerman~\cite[Section~2]{S}. What is new here is a uniform
inequality for every order $n$ and every degree distribution.

Bruhn and Rautenbach~\cite{BR} proved the bound $6^{n/6}$ for at most $2n$ ones and proposed the Fano-plane rate
$24^{n/7}$ for at most $3n$ ones. Shitov~\cite{Sh} proved $3^{(e-n)/4}$ for $e\ge n$. Araujo, Balogh and
Wang~\cite[Theorem~3]{ABW} improved this to $2^{(e-n)/3}$, which gives $2^{2n/3}$ when $e\le3n$, and recorded the
Fano statement as Conjecture~1 in their Section~6. Scheinerman~\cite[Theorem~7.1]{S} also treats unrestricted
total-$kn$ sparsity, with the bound $c_k^n$, where
\[
 c_k=(k^2-1)^{(k-1)/(4k)}k^{1/(2k)}<\sqrt{k};
\]
his results are not confined to fixed row sums. Semonsen~\cite{Se} gives further fixed-row-sum estimates through
linear programming. Hu and Zuo~\cite[Theorem~4]{HZ} give a more recent unrestricted edge-count determinant
estimate, alongside their work on perfect matchings in $C_4$-free graphs; their estimate does not give the
projective-plane constants proved here. For comparison at $r=3$: $2^{2/3}\approx1.5874$, while
$24^{1/7}\approx1.5746$.

\paragraph{Conventions.}
All logarithms are natural. Binary entries are regarded as real numbers. The determinant of the $0\times0$ matrix
is $1$. Blocks in a direct sum need not be isomorphic. The \emph{degree} of a row or column (a \emph{line}) is its
number of ones.

\begin{theorem}\label{thm:main}
Let $r$ be an integer with $3\le r\le 14$ and let $n\ge0$ be an integer. Put $t=r-1$, $R=r^2$, $v=R-t=r^2-r+1$, and
\[
\gamma_r=\frac{v/t-\log(R/t)}{v^2},\qquad
\alpha_r=\frac1r-\frac1{2t}+\Bigl(r-\frac12\Bigr)\gamma_r,\qquad
\ell_r=\frac{\log r+\frac{v-1}{2}\log t}{v}=\frac{\log D_r}{v}.
\]
Then $\gamma_r>0$ and $\alpha_r>0$, and every $n\times n$ binary matrix $A$ with $e$ ones satisfies
\begin{equation}\label{eq:main}
|\det A|\le \exp\bigl(n\ell_r+\alpha_r(e-rn)\bigr).
\end{equation}
Equality holds if and only if, after independent permutations of rows and columns, $A$ is a direct sum of
incidence matrices of projective planes of order $r-1$ (the empty matrix included).
\end{theorem}

Positivity of the constants is elementary: $\gamma_r>0$ because $x-1>\log x$ at $x=R/t>1$ and $v/t=R/t-1$, and
then $\alpha_r>0$ because $1/r-1/(2t)=(r-2)/(2rt)>0$.

\begin{corollary}\label{cor:budget}
Let $3\le r\le 14$ and let $A$ be an $n\times n$ binary matrix with $e\le rn$ ones. Then
$|\det A|\le D_r^{\,n/v}$. In particular $|\det A|\le 24^{n/7}$ whenever $e\le 3n$. Moreover:
\begin{itemize}
\item the inequality is strict if $e<rn$ or if $v$ does not divide $n$;
\item if $r-1$ is a prime power, that is for $r\in\{3,4,5,6,8,9,10,12,14\}$, the bound is attained for every $n$
divisible by $v$;
\item for $r=7$ and $r=11$ it is never attained at positive order, because there are no projective planes of
orders $6$ (Bruck and Ryser~\cite{BruckRyser}) and $10$ (Lam, Thiel and Swiercz~\cite{LTS});
\item for $r=13$ it is attained at some positive order if and only if a projective plane of order $12$ exists.
\end{itemize}
\end{corollary}
\begin{proof}
Since $\alpha_r>0$ and $e-rn\le0$, \eqref{eq:main} gives $|\det A|\le\exp(n\ell_r)=D_r^{\,n/v}$, strictly if
$e<rn$. If equality holds then $e=rn$ and equality holds in~\eqref{eq:main}, so $A$ is a direct sum of
$v\times v$ blocks and $v$ divides $n$. The remaining statements combine the equality case of
Theorem~\ref{thm:main} with the cited existence and nonexistence results.
\end{proof}

The existence classifications in the corollary are external design-theoretic facts. Nonattainment does not by
itself give a better exponential rate, and no such improvement is claimed here for $r=7$, $11$ or $13$.

\paragraph{How the proof goes.}
Let $A$ be nonsingular with row degrees $d_i$ and column degrees $c_j$.
\begin{enumerate}
\item \emph{Normalise.} Dividing each entry by $\sqrt{d_ic_j}$ gives a matrix $M$ of operator norm at most $1$,
whatever the degrees are. So $G=r^2MM^{\top}$ has all eigenvalues in $(0,r^2]$ (Lemma~\ref{lem:contract}).
\item \emph{Majorise the logarithm.} On $(0,r^2]$ the logarithm lies below a quadratic $h$ that touches it at the
two eigenvalues $t$ and $r^2$ of a plane. Hence $\log\det G\le\tr h(G)$, which involves only $\tr G$ and
$\tr G^2$.
\item \emph{Localise.} Expanding the traces turns the bound into a sum of one term per row and one per column,
depending only on the degree of the line and on the average reciprocal degree of the lines it meets. Comparing with
the value at a plane gives a \emph{deficit} $q_r$ for each line, and
$\log|\det A|\le n\ell_r+\alpha_r(e-rn)-\frac12\sum q_r$ (inequality~\eqref{eq:deficit}).
\item \emph{Distribute over the ones.} The deficit of a single line can be negative. But $q_r$ is convex in its
second variable, so it lies above any of its tangents, and a tangent is linear and splits over the ones of the
line. Each one $(i,j)$ of $A$ then receives a contribution $T_r(1/d_i,1/c_j)$ depending only on the two degrees,
and $\sum q_r\ge\sum T_r$.
\item \emph{Certify.} An exact finite computation shows $T_r(1/d,1/c)>0$ for all integers $d,c\ge K+1$ except
$(d,c)=(r,r)$, where $K\in\{1,2\}$ is given in Table~\ref{tab:cert} (Lemma~\ref{lem:edge}). The infinitely many
large degrees are handled by interval boxes, not by sampling.
\item \emph{Peel.} A line of degree at most $K$ is removed by cofactor expansion, using the all-count inequality
for the minors (Lemma~\ref{lem:peel}).
\end{enumerate}
At equality every lost term vanishes, and this forces isolated projective-plane blocks (Section~\ref{sec:equality}).

\begin{table}[t]\centering\small
\begin{tabular}{rrrrlr}\toprule
$r$ & $v$ & $D_r^{1/v}$ & $K$ & Anchor & $10^7\min T_r$ exceeds\\\midrule
3&7&1.574610&1&linear&17482\\
4&13&1.847235&1&linear&37649\\
5&21&2.089198&1&linear&18842\\
6&31&2.308410&1&linear&10371\\
7&43&2.510041&1&linear&6167\\
8&57&2.697612&1&linear&3894\\
9&73&2.873633&1&linear&2579\\
10&91&3.039955&1&quadratic&1999\\
11&111&3.197992&2&linear&1262\\
12&133&3.348848&2&cubic&1035\\
13&157&3.493405&2&cubic&772\\
14&183&3.632379&2&cubic&588\\\bottomrule
\end{tabular}
\caption{Parameters of the proof for each density $r$. $D_r^{1/v}$ is the exponential rate (decimals are
illustrative only). Lines of degree at most $K$ are removed by cofactor peeling. ``Anchor'' names the function
$\varphi$ of Section~\ref{sec:edge}. The last column is a strict rational lower bound, with denominator $10^7$,
for $T_r(1/d,1/c)$ over all integer pairs $K+1\le d\le c\le 12r$ other than $(r,r)$. All tail-box lower bounds
and all peeling margins exceed $3/100$.}
\label{tab:cert}
\end{table}

\section{Notation}\label{sec:notation}
Throughout Sections~\ref{sec:gram}--\ref{sec:equality} the integer $r\in\{3,\dots,14\}$ is fixed and dropped
from the subscripts where convenient. The following symbols are used with a fixed meaning.

\begin{center}\small
\begin{tabular}{ll}\toprule
$t=r-1$,\ \ $R=r^2$,\ \ $v=R-t$ & plane order, large Gram eigenvalue, number of points\\
$d_i$, $c_j$ & degree of row $i$, of column $j$\\
$e=\sum_id_i=\sum_jc_j$ & number of ones\\
$\gamma$, $b=\frac1t+2\gamma t$, $a=\log t-bt+\gamma t^2$ & coefficients of the majorant $h(z)=a+bz-\gamma z^2$\\
$u_i=\frac1{d_i}\sum_{j:\,A_{ij}=1}\frac1{c_j}$ & mean reciprocal degree of the columns meeting row $i$\\
$w_j=\frac1{c_j}\sum_{i:\,A_{ij}=1}\frac1{d_i}$ & mean reciprocal degree of the rows meeting column $j$\\
$\alpha$, $\beta=\frac r{2t}-\gamma\bigl(R+\frac r2\bigr)$ & first-order coefficients at the plane point\\
$F(d,u)$, $F_0=F(r,1/r)$ & contribution of one line, and its value in a plane\\
$q_r(d,u)$ & vertex deficit, defined in~\eqref{eq:qdef}\\
$\varphi$, $T_r(x,y)$ & anchor function and edge function of Section~\ref{sec:edge}\\\bottomrule
\end{tabular}
\end{center}

\noindent
In a plane incidence matrix every degree equals $r$ and every $u_i$ and $w_j$ equals $1/r$. We call
$(d,u)=(r,1/r)$ the \emph{plane point}.

\section{The normalised Gram matrix and the vertex deficit}\label{sec:gram}
Let $A$ be a nonsingular $n\times n$ binary matrix. Every row and column then contains a one, so all
$d_i\ge1$ and $c_j\ge1$. Put
\[
M_{ij}=\frac{A_{ij}}{\sqrt{d_ic_j}},\qquad G=R\,MM^{\top}.
\]

\begin{lemma}[contraction]\label{lem:contract}
The Euclidean operator norm satisfies $\|M\|\le1$. Hence the eigenvalues of $G$ lie in $(0,R]$.
\end{lemma}
\begin{proof}
For a real vector $x$, the Cauchy--Schwarz inequality gives
\[
\Bigl(\sum_jM_{ij}x_j\Bigr)^2\le\Bigl(\sum_j\frac{A_{ij}}{d_i}\Bigr)\Bigl(\sum_j\frac{A_{ij}x_j^2}{c_j}\Bigr)
=\sum_j\frac{A_{ij}x_j^2}{c_j}.
\]
Summing over $i$ gives $\|Mx\|^2\le\sum_jx_j^2$, since column $j$ has $c_j$ ones. So the eigenvalues of
$MM^\top$ are at most $1$, and they are positive because $\det M\ne0$.
\end{proof}

Since $\det G=R^n(\det A)^2/(\prod_i d_i\prod_j c_j)$ and $R^n=r^{2n}$,
\begin{equation}\label{eq:logdet}
\log|\det A|^2=\log\det G+\sum_i\log\frac{d_i}{r}+\sum_j\log\frac{c_j}{r}.
\end{equation}

\paragraph{A quadratic majorant of the logarithm.}
Let $h(z)=a+bz-\gamma z^2$ with $a,b,\gamma$ as in Section~\ref{sec:notation}. These coefficients are determined
by the three conditions
\[
h(t)=\log t,\qquad h'(t)=\frac1t,\qquad h(R)=\log R,
\]
that is, $h$ is the Hermite interpolant of $\log$ with a double node at $t$ and a simple node at $R$. Indeed
$h'(t)=b-2\gamma t=1/t$, $h(t)=a+bt-\gamma t^2=\log t$, and
$h(R)=\log t+(R-t)/t-\gamma(R-t)^2=\log R$ by the definition of $\gamma$. For $z>0$,
\[
 h(z)-\log z=(z-t)^2(R-z)
   \int_0^\infty\frac{ds}{(s+t)^2(s+R)(s+z)}.
\]
This identity follows by writing $\log z=\int_0^\infty\bigl(\frac1{s+1}-\frac1{s+z}\bigr)ds$ and subtracting,
inside the integral, the Hermite interpolant of $z\mapsto 1/(s+z)$ at the same nodes. The integral converges and
is strictly positive. Hence
\begin{equation}\label{eq:hermite}
\log z\le h(z)\quad(0<z\le R),\qquad\text{with equality exactly at }z\in\{t,R\}.
\end{equation}
The nodes are the two eigenvalues of $BB^\top=tI+J$ for a plane incidence matrix $B$, which is why they are
chosen. Applying~\eqref{eq:hermite} to every eigenvalue of $G$ gives
\begin{equation}\label{eq:trace}
\log\det G\le na+b\,\tr G-\gamma\,\tr G^2 .
\end{equation}

\paragraph{The two traces.}
With $u_i$ and $w_j$ as in Section~\ref{sec:notation},
\[
\tr G=R\sum_{i,j}\frac{A_{ij}}{d_ic_j}=R\sum_iu_i=R\sum_jw_j,
\qquad \sum_id_iu_i=\sum_jc_jw_j=n,
\]
the last identity because $\sum_id_iu_i=\sum_{j}\frac1{c_j}\sum_iA_{ij}=n$, and symmetrically. For the second trace,
\[
\tr G^2=R^2\sum_{i,i'}\Bigl(\sum_jM_{ij}M_{i'j}\Bigr)^2
=R^2\sum_{i,i',j,j'}\frac{A_{ij}A_{i'j}A_{ij'}A_{i'j'}}{d_id_{i'}c_jc_{j'}} .
\]
Split the quadruples according to whether $i=i'$ and whether $j=j'$. The terms with $i=i'$ sum to $\sum_iu_i^2$,
and those with $j=j'$ sum to $\sum_jw_j^2$. The terms with both $i=i'$ and $j=j'$ are counted in each of these
two sums, and they sum to
\[
Q=\sum_{A_{ij}=1}\frac1{d_i^2c_j^2}.
\]
The terms with $i\ne i'$ and $j\ne j'$ are the \emph{rectangles}: each unordered pair of rows together with an
unordered pair of columns appears in four orderings, so these terms sum to $4W$, where
\[
W=\sum\frac1{d_id_{i'}c_jc_{j'}}\ \ \text{over } i<i',\ j<j' \text{ with } A_{ij}=A_{ij'}=A_{i'j}=A_{i'j'}=1 .
\]
Therefore
\begin{equation}\label{eq:trace2}
\tr G^2=R^2\Bigl(\sum_iu_i^2+\sum_jw_j^2-Q+4W\Bigr),\qquad W\ge0 .
\end{equation}
In~\eqref{eq:trace} the second trace has the negative coefficient $-\gamma$, so we need a \emph{lower} bound for
$\tr G^2$. We discard $4W\ge0$ and bound $Q$ from above: since
$\frac1{d^2c^2}\le\frac12\bigl(\frac1{d^3c}+\frac1{dc^3}\bigr)$ (the difference is $\frac{(d-c)^2}{2d^3c^3}$),
\[
Q\le\frac12\sum_{A_{ij}=1}\Bigl(\frac1{d_i^3c_j}+\frac1{d_ic_j^3}\Bigr)
=\frac12\Bigl(\sum_i\frac{u_i}{d_i^2}+\sum_j\frac{w_j}{c_j^2}\Bigr).
\]
Inserting this and~\eqref{eq:trace2} into~\eqref{eq:trace}, writing $\tr G=\frac R2\sum_iu_i+\frac R2\sum_jw_j$,
and using~\eqref{eq:logdet}, we obtain a bound that is a sum over the lines:
\begin{equation}\label{eq:sep}
\log|\det A|^2\le na+\sum_iF(d_i,u_i)+\sum_jF(c_j,w_j),\qquad
F(d,u)=\Bigl(\frac{bR}2+\frac{\gamma R^2}{2d^2}\Bigr)u-\gamma R^2u^2+\log\frac dr .
\end{equation}

\paragraph{The vertex deficit.}
In a plane every line contributes $F_0=F(r,1/r)=\frac{br}2-\gamma\bigl(R-\frac r2\bigr)$. Define
\begin{equation}\label{eq:qdef}
q_r(d,u)=F_0+\alpha(d-r)+\beta(du-1)-F(d,u).
\end{equation}
The constants $\alpha$ and $\beta$ of Section~\ref{sec:notation} are exactly the ones for which $q_r$ and both
of its first partial derivatives vanish at the plane point $(r,1/r)$. Moreover
\[
 a+2F_0=\log t+\frac1t-v\gamma
       =\log t+\frac{\log(R/t)}v=2\ell.
\]
These are algebraic identities in $r$; a symbolic replayer is supplied with the paper as a control. Now sum
\eqref{eq:qdef} over the rows, using $\sum_id_i=e$ and $\sum_id_iu_i=n$:
\[
\sum_iF(d_i,u_i)=nF_0+\alpha(e-rn)-\sum_iq_r(d_i,u_i),
\]
and likewise for the columns. With~\eqref{eq:sep} and $a+2F_0=2\ell$ this gives the central inequality
\begin{equation}\label{eq:deficit}
\log|\det A|\le n\ell+\alpha(e-rn)-\frac12\Bigl(\sum_iq_r(d_i,u_i)+\sum_jq_r(c_j,w_j)\Bigr).
\end{equation}
So~\eqref{eq:main} follows whenever the total deficit is nonnegative. A single deficit $q_r(d,u)$ can be
negative; the next section shows that the total is nonnegative when all degrees exceed $K$.

\section{Distributing the deficit over the ones}\label{sec:edge}
For fixed $d$ the function $u\mapsto q_r(d,u)$ is a convex quadratic, because
$\partial_u^2q_r=2\gamma R^2>0$. A convex function lies above each of its tangent lines. Fix a function
$\varphi$ on $(0,1]$, the \emph{anchor}, with $\varphi(1/r)=1/r$; for a line of degree $d$ we take the tangent at
the point $u=\varphi(1/d)$:
\[
q_r(d,u)\ \ge\ q_r\bigl(d,\varphi(\tfrac1d)\bigr)+\partial_uq_r\bigl(d,\varphi(\tfrac1d)\bigr)\,\bigl(u-\varphi(\tfrac1d)\bigr)
\qquad\text{for all real }u .
\]
The right side is linear in $u$. For row $i$, with $x=1/d_i$, the number $u_i=x\sum_{j:A_{ij}=1}\frac1{c_j}$ is
an average over the $d_i$ ones of the row, and $x\,d_i=1$. Hence the right side equals
$\sum_{j:A_{ij}=1}g(1/d_i,1/c_j)$, where
\[
g(x,y)=x\Bigl[q_r\bigl(\tfrac1x,\varphi(x)\bigr)+\partial_uq_r\bigl(\tfrac1x,\varphi(x)\bigr)\,\bigl(y-\varphi(x)\bigr)\Bigr].
\]
The same holds for columns with the roles of the two degrees exchanged. Adding the two, every one of $A$
receives one term from its row and one from its column:

\begin{lemma}[edge decomposition]\label{lem:split}
For every nonsingular binary matrix $A$,
\[
\sum_iq_r(d_i,u_i)+\sum_jq_r(c_j,w_j)\ \ge\ \sum_{A_{ij}=1}T_r\Bigl(\frac1{d_i},\frac1{c_j}\Bigr),
\qquad T_r(x,y)=g(x,y)+g(y,x).
\]
\end{lemma}

The inequality holds for any choice of $\varphi$; the choice only affects how good it is. We use
\[
\varphi_{\rm lin}(x)=\tfrac{2}{5r}+\tfrac35x,\qquad \varphi_{\rm quad}(x)=-\tfrac1{100}+\tfrac65x-x^2\ \ (r=10),\qquad
\varphi_{\rm cub}(x)=x-\tfrac23(x-\tfrac1r)^2-\tfrac32(x-\tfrac1r)^3 ,
\]
as listed in Table~\ref{tab:cert}. Each satisfies $\varphi(1/r)=1/r$. At the plane point $q_r$ and
$\partial_uq_r$ vanish, hence $T_r(1/r,1/r)=0$ exactly.

Multiplying by $x$ in the definition of $g$ removes all singularities: $g$ is a polynomial in $x$, $y$ and
$\varphi(x)$ plus the term $x\log(rx)$. Expanding,
\begin{align}\label{eq:Texpanded}
T_r(x,y)={}&2\alpha+(F_0-r\alpha)(x+y)+x\log(rx)+y\log(ry)-bRxy\nonumber\\
&+\gamma R^2\left[2xy\{\varphi(x)+\varphi(y)\}-x\varphi(x)^2-y\varphi(y)^2
                              -\frac{xy(x^2+y^2)}2\right].
\end{align}
With $x\log(rx)=0$ at $x=0$ the formula extends continuously to the closed nonnegative quadrant.
Formula~\eqref{eq:Texpanded} specifies exactly what the certificate evaluates.

\begin{lemma}[edge certificate]\label{lem:edge}
For each $3\le r\le 14$, with the anchor and the integer $K$ of Table~\ref{tab:cert}, $T_r(1/d,1/c)>0$ for all
integers $d,c\ge K+1$ with $(d,c)\neq(r,r)$.
\end{lemma}
\begin{proof}[Proof by an exact finite certificate]
Put $N=12r$ and $H=1/(N+1)$. By the symmetry $T_r(x,y)=T_r(y,x)$, all pairs of reciprocal integer degrees are
covered by:
\begin{enumerate}
\item[(i)] the points $(1/d,1/c)$ with $K+1\le d\le c\le N$, excluding $(d,c)=(r,r)$;
\item[(ii)] the segments $\{1/d\}\times[0,H]$ for $K+1\le d\le N$, which contain all pairs with $d\le N<c$;
\item[(iii)] the square $[0,H]^2$, which contains all pairs with $d,c>N$.
\end{enumerate}
The standard-library program \texttt{verify\_family\_exact.py} evaluates~\eqref{eq:Texpanded} on each of these
points and boxes by integer interval arithmetic with scale $10^{50}$. Every logarithm is enclosed using a rational
series with an explicit remainder; Appendix~\ref{app:exact} gives the arithmetic. Every point and box has a
strictly positive lower endpoint, and no box needs to be subdivided. Table~\ref{tab:cert} gives conservative
rational lower bounds for~(i); every lower bound in~(ii) and~(iii) exceeds $3/100$. In total the certificate
consists of $71\,500$ points and $1\,220$ boxes over the twelve values of $r$. The whole infinite range of
degrees is therefore covered, not sampled. The zero at the plane point $(r,r)$ is an exact algebraic identity,
not a numerical enclosure.
\end{proof}

\section{Cofactor peeling}\label{sec:peel}
\begin{lemma}\label{lem:peel}
Suppose~\eqref{eq:main} holds for all binary matrices of order $n-1$, and the binary matrix $A$ of order $n\ge1$
has a row or column of degree $k\ge1$ with
\begin{equation}\label{eq:peelmargin}
\log k+\alpha(r-k)<\ell .
\end{equation}
Then~\eqref{eq:main} holds for $A$ with strict inequality.
\end{lemma}
\begin{proof}
Transpose if needed, so that the line is a row. Laplace expansion along it gives
$|\det A|\le\sum_{j}|\det A^{(j)}|$, where $j$ runs over the $k$ columns in which the row has a one and
$A^{(j)}$ is obtained by deleting the row and column $j$. Each $A^{(j)}$ is a binary matrix of order $n-1$ with
at most $e-k$ ones. By hypothesis and $\alpha>0$,
\[
|\det A|\le k\exp\bigl((n-1)\ell+\alpha(e-k-r(n-1))\bigr)
=\exp\bigl(n\ell+\alpha(e-rn)\bigr)\cdot\exp\bigl(\log k+\alpha(r-k)-\ell\bigr),
\]
and the last factor is less than $1$ by~\eqref{eq:peelmargin}.
\end{proof}
Note that the minors $A^{(j)}$ are arbitrary binary matrices: their number of ones is not controlled relative to
$r(n-1)$. This is the point where the all-count form of~\eqref{eq:main} is used.

The exact certificate also verifies~\eqref{eq:peelmargin} for $k=1$ and every $r$, and for $k=2$ when
$11\le r\le14$; that is, for all $1\le k\le K$. The smallest margin $\ell-\alpha(r-k)-\log k$ is $0.0352$, at
$r=11$, $k=2$.

\section{Proof of the inequality}\label{sec:proof}
We prove~\eqref{eq:main} by induction on $n$. For $n=0$ both sides equal $1$. Let $n\ge1$ and assume the
inequality for order $n-1$.
\begin{itemize}
\item If $A$ is singular, the left side is $0$ and the right side is positive.
\item If $A$ is nonsingular, every line has degree at least $1$. If some line has degree $k$ with $1\le k\le K$,
Lemma~\ref{lem:peel} gives~\eqref{eq:main}, strictly.
\item Otherwise $A$ is nonsingular and all degrees are at least $K+1$. Then by~\eqref{eq:deficit},
Lemma~\ref{lem:split} and Lemma~\ref{lem:edge},
\[
\log|\det A|\le n\ell+\alpha(e-rn)-\frac12\sum_{A_{ij}=1}T_r\Bigl(\frac1{d_i},\frac1{c_j}\Bigr)\le n\ell+\alpha(e-rn).
\]
\end{itemize}
This proves the inequality in Theorem~\ref{thm:main}. \qed

\section{Equality: actual incidence blocks}\label{sec:equality}
Suppose equality holds in~\eqref{eq:main} for a matrix $A$ of positive order. We retrace the proof and use that
every inequality in it must be an equality.

\paragraph{All degrees equal $r$.}
$A$ is nonsingular, and since peeling is strict every degree exceeds $K$. So the third case of
Section~\ref{sec:proof} applies and $\sum_{A_{ij}=1}T_r(1/d_i,1/c_j)=0$. By Lemma~\ref{lem:edge} every term is
nonnegative and vanishes only if $(d_i,c_j)=(r,r)$. Every line contains a one, so all row and column degrees
equal $r$. Consequently $M=A/r$ and $G=AA^\top$.

\paragraph{Spectrum and rectangles.}
Equality in~\eqref{eq:trace} puts every eigenvalue of $G$ in $\{t,R\}$, by~\eqref{eq:hermite}. Equality in the
step that discarded $4W$ forces $W=0$, since $\gamma>0$ and all rectangle weights are positive. So $A$ has no
rectangle: two distinct rows have at most one common column.

\paragraph{Classes of rows.}
The symmetric matrix $C=AA^\top-tI$ has diagonal entries $r-t=1$, and its off-diagonal entries are the numbers of
common columns of two rows, which are $0$ or $1$. So $C$ is binary. Its eigenvalues lie in $\{0,v\}$, and all row
sums of $AA^\top$ equal $r^2$, so
\[
 C^2=vC,\qquad C\mathbf1=v\mathbf1.
\]
Thus each row of $C$ has exactly $v$ ones. If $C_{ij}=1$, then $(C^2)_{ij}=v$ says that rows $i$ and $j$ of $C$,
two binary vectors with $v$ ones each, have dot product $v$; so they are identical. If $C_{ij}=0$, their dot
product is $0$. Since $C_{ii}=1$, the relation $C_{ij}=1$ is an equivalence relation whose classes have exactly
$v$ elements, and $C$ is a direct sum of all-ones blocks $J_v$.

\paragraph{Square blocks.}
Rows in different classes have no common column, so each column meets only one class. A class of $v$ rows contains
$rv$ ones, and each column meeting it has all of its $r$ ones in the class; so exactly $v$ columns meet it.
Permuting rows and columns independently therefore puts $A$ into block-diagonal form with square $v\times v$
blocks $B$ satisfying
\[
 BB^\top=tI+J_v,\qquad B\mathbf1=B^\top\mathbf1=r\mathbf1.
\]
Each block is nonsingular, and $BJ_v=J_vB=rJ_v$, so
$B^\top B=B^{-1}(BB^\top)B=B^{-1}(tI+J_v)B=tI+J_v$. Hence two distinct columns also meet in exactly one row: $B$
is the incidence matrix of a symmetric $2$-$(v,r,1)$ design, that is, of a projective plane of order $t$. The
argument yields actual isolated blocks of $A$, not merely the spectral parameters of a plane.

\paragraph{Converse.}
Such a block has $|\det B|^2=\det(tI+J_v)=R\,t^{v-1}$, so $|\det B|=D_r=e^{v\ell}$, and it has exactly $rv$
ones. Determinants multiply over direct sums, and for a direct sum of $m$ blocks $n=mv$ and $e=rn$, so the right
side of~\eqref{eq:main} is $e^{n\ell}=D_r^{\,m}$. The empty direct sum gives the equality at order $0$. This
completes the proof of Theorem~\ref{thm:main}. \qed

\section{Scope, controls and limitations}\label{sec:scope}
\begin{remark}
With the anchors above the edge inequality fails at $(d,c)=(3,3)$ for $r=15$ and $r=16$, while cofactor peeling
of degree-$3$ lines is not available there. The method as stated therefore stops at $r=14$. For $r\le6$ a simpler
separable argument, bounding each $q_r(d,u)$ from below directly, already suffices; it fails for $r\ge7$ near
$d\approx2r$, which is why the tangent decomposition is needed.
\end{remark}

\paragraph{What is and is not a proof premise.}
The proof uses exactly two computed facts: Lemma~\ref{lem:edge} and the peeling margins~\eqref{eq:peelmargin}
for $k\le K$. Both are established by the exact-integer certificate of Appendix~\ref{app:exact}. Everything else
shipped with the paper is a control and not a premise: a separate outward-rounded interval evaluation of the same
inequality, a symbolic check of the algebraic identities for general $r$, finite-field constructions of planes of
orders $q\in\{2,3,4,5,7,8,9,11,13\}$ verifying $BB^\top=qI+J$ and the determinant by exact Bareiss elimination,
an independent interval re-derivation of Lemma~\ref{lem:edge} directly from the tangent definition of $T_r$, and
searches over small matrices (exhaustive up to order $5$, hill-climbing up to order $10$), which find no
violation and recover the Fano block at $n=7$, $r=3$. No bounded matrix census establishes a statement for all
orders.

\paragraph{Related statements not proved here.}
Density $16$ has a separate proof using additional positive spectral terms and local resource allocation, with
its own technical companion. That result neither enlarges the density range of Theorem~\ref{thm:main} nor
establishes the density-$15$ case or a theorem for all densities. The classical projective-plane examples and the
earlier total-sparsity bounds cited in the introduction are not claimed as new.

\paragraph{Review status.}
This paper has not been peer reviewed. The inequalities of Theorem~\ref{thm:main} and Corollary~\ref{cor:budget}
and the equality case in its row-class form are machine-checked in Lean (Appendix~\ref{app:lean}); a machine
check certifies the formal statements, not their novelty.

\paragraph{AI assistance.}
AI tools (OpenAI's ChatGPT and Codex, and Anthropic's Claude), directed by the author, assisted mathematical
exploration, proof engineering, formalisation, computational checking, literature research and manuscript
preparation, including the revision for this version.
The author is responsible for the mathematical statements, proofs, source comparisons, and final text.

\paragraph{Changes from version 1.0.}
The theorem, the constants, the certificate and the proof are unchanged. The exposition was reorganised: the
introduction now states the problem and the extremal examples before the history; a notation section was added;
the steps leading to~\eqref{eq:sep} and~\eqref{eq:deficit} are written out; the edge decomposition is stated as
Lemma~\ref{lem:split}; the anchor function is now called $\varphi$ and the majorant $h$, to avoid clashes with
the matrix $A$ and the deficit $q_r$; and Appendix~\ref{app:lean} describes the formal statement files and their public repository.

\appendix
\section{Exact certificate arithmetic}\label{app:exact}
The only computational obligations in the proof are Lemma~\ref{lem:edge} and the finitely many peeling
margins~\eqref{eq:peelmargin}. The supplied verifier uses only the Python standard library, and every acceptance
decision is a comparison of integers.

\paragraph{Logarithms.}
For rational $\rho\in[1,2]$, set $z=(\rho-1)/(\rho+1)$. With $M=100$,
\[
 2\sum_{j=0}^{M-1}\frac{z^{2j+1}}{2j+1}
 \le\log \rho\le
 2\sum_{j=0}^{M-1}\frac{z^{2j+1}}{2j+1}
 +\frac{2z^{2M+1}}{(2M+1)(1-z^2)}.
\]
This is the positive-term series $\log\rho=2\operatorname{artanh}z$; bounding all remaining denominators below by
$2M+1$ gives the geometric remainder. Inversion and powers of $2$ reduce every positive rational argument to
$[1,2]$, and the same formula encloses $\log2$.

\paragraph{Intervals.}
Intervals are stored as integer endpoints divided by $S=10^{50}$. Rational lower endpoints are rounded down and
upper endpoints up. Addition is exact on the grid. For multiplication the minimum and maximum of the four
endpoint products are taken and rounded outward after division by $S$. For division by an interval of one sign,
its reciprocal is enclosed and then multiplied; an interval containing zero is never inverted. By induction on the
expression, every polynomial operation in~\eqref{eq:Texpanded}, including the coefficients $\gamma$, $\alpha$,
$b$ and $F_0$, is enclosed.

\paragraph{The term $x\log(rx)$.}
At a point $x=1/d$ the term is enclosed directly by the series. On a tail interval, let $\widehat H\ge1/(N+1)$ be
the grid-rounded upper endpoint. The verifier checks $3r\widehat H<1$ and $\log3>1$ exactly. Thus the derivative
$\log(rx)+1$ is negative on $(0,\widehat H]$, so
\[
 x\log(rx)\in[\widehat H\log(r\widehat H),0]
       \quad(0\le x\le\widehat H).
\]
The lower endpoint is again enclosed by the rational series. The slightly enlarged closed interval contains every
reciprocal tail point. Neither Euler's number nor a transcendental minimiser enters the program.

\paragraph{Coverage and controls.}
For each $r$ the program evaluates every unordered pair of the finite window, the $N-K$ segments, and the single
square. Every retained lower endpoint must be positive. A timeout, an uncertain sign or an unresolved box cannot
count as a pass. Three deliberately altered configurations must be rejected: linear anchors at $r=10$ and
$r=12$, and omitted degree-two peeling at $r=13$. Rejection means ``not certified''; it is not in itself a
determinant counterexample.

The complete receipt records the scale, the series length, the source SHA-256, the pair counts, all lower bounds
and the rejected controls. Standard and optimised Python runs agree byte for byte. A separate arithmetic review
checks interval containment against exact fractions and derives~\eqref{eq:Texpanded} symbolically from the
tangent definition. The repository README gives the commands.

\section{Formal verification}\label{app:lean}
The inequalities and the equality cases are formalised in Lean~4 with Mathlib, in $98$ proof modules. The
package is in the public repository
\begin{center}
\url{https://github.com/jjtripodo-lgtm/sparse-binary-determinant-bounds-lean}
\end{center}
The statements intended for outside audit are collected in its short file \texttt{Challenge.lean}, which imports
only Mathlib. In the namespace \texttt{SparseDeterminant} it states, for real matrices all of whose entries are
$0$ or $1$:
\begin{itemize}
\item \texttt{det\_le\_all\_count}: inequality~\eqref{eq:main} for $3\le r\le14$ and every $n$, with the
constants $\gamma_r$, $\alpha_r$, $\ell_r$ written out as explicit definitions;
\item \texttt{slope\_pos}: $\alpha_r>0$ for real $r>2$;
\item \texttt{det\_le\_budget}: $|\det A|\le D_r^{\,n/v}$ when the number of ones is at most $rn$;
\item \texttt{det\_lt\_budget\_of\_not\_dvd}: strict inequality in the budget bound when $v\nmid n$;
\item \texttt{bruhn\_rautenbach}: $|\det A|\le 24^{n/7}$ when the number of ones is at most $3n$;
\item \texttt{det\_eq\_all\_count\_iff} and \texttt{det\_eq\_budget\_iff}: equality holds in~\eqref{eq:main},
respectively in the budget bound, if and only if every class of rows connected by sharing a column has exactly
$v$ rows, each of degree $r$, any two of which share exactly one column.
\end{itemize}
\texttt{Solution.lean} proves these statements from the development. The equality statements are the first three
paragraphs of Section~\ref{sec:equality}; the rearrangement into block-diagonal form (the paragraph ``Square
blocks'') and the existence and nonexistence of projective planes are not formalised.

The formal route to Lemma~\ref{lem:edge} differs from the certificate of this paper: it uses exact rational
inequalities checked by the Lean kernel for degrees up to $3r$ and an analytic bound for larger degrees. The
concrete theorems above discharge every scalar premise.

On 1 December 2026 all 98 proof modules published with version~1.0 compiled from source with Lean 4.31.0-rc1.
The old top-level \texttt{lake build} exited nonzero because the library glob also expects a root module absent
from version~1.0. The full build of the port to Lean 4.35.0-rc2 succeeded. In both replays the checked theorems depend
only on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. For the ported sources,
\texttt{lake comparator} accepted \texttt{Solution} against \texttt{Challenge} with the Lean kernel and the two
independent kernels bundled with the toolchain. These are local runs by the author's tools, not an external
registration.

\end{document}